\documentclass[11pt,oneside,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,booktabs,microtype}
\usepackage[letterpaper,textwidth=6in,textheight=9in,centering]{geometry}
\usepackage[hidelinks,pdftitle={A deletion inequality for independent transversals in at most six rows}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\gap}{\mathcal D}
\newcommand{\N}{[n]}
\newcommand{\one}{\tfrac12}
\newcommand{\hlink}[2]{\href{https://hexagonmath.org/pdf/#1}{Hexagon #2}}
\title[A deletion inequality for independent transversals]{A deletion inequality for independent\\ transversals in at most six rows}
\author{Zijun Meng}
\date{27 December 2026}

\subjclass[2020]{05C69, 05C35, 05C30}
\keywords{Independent transversals, weighted graphs, deletion inequalities, exact certificates}
\begin{document}

\begin{abstract}
An independent transversal chooses one vertex from each of $n$ rows
of a graph, with no two chosen vertices adjacent. Give the vertices
nonnegative real masses so that each row has mass two and each
neighborhood has mass at most one. Let $Z$ count independent transversals
weighted by the product of their vertex masses, and let $Z_i$ be the
count after deleting row $i$. We extend Sinity's bound
$\sum_i Z/Z_i\ge2$ from three rows to six by proving
$\sum_i Z_i\le n^2Z/2$ with an explicit remainder. For $3\le n\le6$,
equality in the ratio bound holds exactly for rings after removing
zero-mass vertices.
\end{abstract}
\maketitle
\vspace{-1.1\baselineskip}

\section{The counting problem and the results}\label{setup}
Choose one option from each of $n$ lists, avoiding incompatible pairs.
If we leave one list until last, how much choice remains on average?

\subsection{Rows, labels and conflicts}
The lists, called \emph{rows} $R_1,\ldots,R_n$, are disjoint finite sets.
Their entries, called \emph{labels}, form the vertices of a simple
undirected graph. Edges join incompatible labels in distinct rows.

Give each label $x$ a real mass $w(x)\ge0$. For a set $A$ of labels
write $w(A)=\sum_{x\in A}w(x)$. Let $N(x)$ denote the neighbors of $x$.
We assume
\[
  w(R_i)=2 \quad (1\le i\le n), \qquad w(N(x))\le1 \quad (x\text{ any label}).
\]
The second bound counts neighbors across all other rows together.
A single label can have mass greater than one.

\subsection{What we count}
Put $\N=\{1,\ldots,n\}$. For $S\subseteq\N$, a \emph{transversal on $S$} is a tuple
$t=(x_i)_{i\in S}$ with $x_i\in R_i$. It is \emph{independent} if no
two of its labels conflict. Let $\mathcal I(S)$ be the set of these
independent transversals. Their weighted count is
\[
  Z(S)=\sum_{t\in\mathcal I(S)} \omega(t),\qquad
  \omega(t)=\prod_{i\in S}w(x_i).
\]
Unit masses give ordinary counts. The empty choice has weight one.
Write $Z=Z(\N)$ and $Z_i=Z(\N\setminus\{i\})$. After deleting row $i$,
each independent choice on the remaining rows contributes its weight
to $Z_i$, even if it has no completion.

\subsection{A three-row example}\label{example}
The numbers in parentheses are masses.

\smallskip
\noindent
\begin{minipage}[c]{.42\linewidth}
\centering\small
\setlength{\unitlength}{1pt}
\begin{picture}(166,75)
\linethickness{.6pt}
\put(44,11){\line(0,1){52}}
\put(2,63){\makebox(28,0)[l]{Row 1}}
\put(2,37){\makebox(28,0)[l]{Row 2}}
\put(2,11){\makebox(28,0)[l]{Row 3}}
\put(44,63){\circle*{4.6}}\put(51,63){\makebox(44,0)[l]{$a\;(\one)$}}
\put(44,37){\circle*{4.6}}\put(51,37){\makebox(44,0)[l]{$b\;(1)$}}
\put(44,11){\circle*{4.6}}\put(51,11){\makebox(44,0)[l]{$c\;(\one)$}}
\put(107,63){\circle*{4.6}}\put(114,63){\makebox(44,0)[l]{$a'\;(\tfrac32)$}}
\put(107,37){\circle*{4.6}}\put(114,37){\makebox(44,0)[l]{$b'\;(1)$}}
\put(107,11){\circle*{4.6}}\put(114,11){\makebox(44,0)[l]{$c'\;(\tfrac32)$}}
\end{picture}
\end{minipage}\hfill
\begin{minipage}[c]{.565\linewidth}
The only edges are $ab$ and $bc$, so $b$ has two
neighbors of total mass $\one+\one=1$. Choosing $b$ forces $a'$ and
$c'$. Choosing $b'$ allows all four pairs from the other rows.
The five admissible triples have total weight
\[
 Z=\underbrace{\tfrac32\cdot1\cdot\tfrac32}_{b\text{ chosen}}
 +\underbrace{2\cdot1\cdot2}_{b'\text{ chosen}}=\tfrac{25}4.
\]
\end{minipage}

\smallskip\noindent
Deleting row 2 removes both edges, so $Z_2=2\cdot2=4$. Deleting row 1
leaves only the conflict $bc$, so $Z_1=4-1\cdot\one=7/2$. By symmetry $Z_3=7/2$.

\newpage
\subsection{Completing a partial choice}
Suppose $Z_i>0$. Draw an independent choice $t$ on the other rows
with probability $\omega(t)/Z_i$. Let $A_i(t)$ be the mass of labels
in row $i$ compatible with $t$. Since the completions of $t$ have
total weight $\omega(t)A_i(t)$, the mean available mass is
$\E A_i(t)=Z/Z_i$. In the example, $b'$ is always available and $b$
is available only for $(a',c')$, so $Z/Z_2=1+(\tfrac32)^2/4=25/16$.

Sinity \cite[Section~7, Question~1]{two} asks whether these means sum to
at least two. For positive counts, Cauchy--Schwarz gives the implication
\[
 \sum_i Z_i\le \frac{n^2 Z}{2}
 \quad\Longrightarrow\quad
 \sum_i\frac{Z}{Z_i}\ge \frac{n^2 Z}{\sum_i Z_i}\ge2 .
\]
Sinity \cite[Section~7]{two} found no violation of the deletion bound
on the left in tests through seven rows, but gave a counterexample on
$1002$ rows. In that example, joining two rows whenever they contain
a conflicting pair gives a tree, so the ratio bound still holds
by \cite[Theorem~2.2]{two}.

We settle the first three cases of the ratio question left open
in \cite{two}, namely $n=4,5,6$. We prove the deletion bound by hand
through four rows and by integer certificates for five and six.
An explicit remainder lets us characterize equality.

\subsection{The counting conjecture}
With $2d$ labels of mass $1/d$ per row, the maximum degree is at most $d$
and there are $d^n Z$ independent transversals. The conjecture of Buys,
Kang and Ozeki \cite{BKO} in the form of \cite[Conjecture~4]{CHKW}
predicts $Z\ge2$. This is known for $n\le7$ \cite{count}. The ratio
question asks how $Z$ compares with the counts after deletion.

\subsection{Measuring conflicts}
Draw one label $X_i$ from each row independently with
$\Pr(X_i=x)=w(x)/2$. On $\N$ form the random graph $H$ by joining $i$
and $j$ when $X_i$ and $X_j$ conflict. Each tuple $t$ has probability
$\omega(t)/2^n$, so
\[
  \Pr(H\text{ has no edges})=\frac{Z}{2^n},\qquad
  \Pr(H-i\text{ has no edges})=\frac{Z_i}{2^{n-1}},
\]
where $H-i$ deletes vertex $i$ and its incident edges.

Let $h$ count the edges of $H$ and $Q=\E h$. Given $X_i=x$ of positive
mass, the expected degree of $i$ is $w(N(x))/2\le1/2$. Summing degrees
gives $2Q\le n/2$. For a triple $T$ of rows, let $e_T$ count the edges
within $T$. Put
\[
 U(H)=\sum_{\substack{T\subseteq\N\\ |T|=3}} (e_T-1)_+,\qquad (z)_+=\max(z,0).
\]
A triple contributes one for two edges, two for a triangle and zero
otherwise. In our example each edge has probability $1/8$ and both
occur with probability $1/32$, so $Q=1/4$ and $\E U(H)=1/32$.

\begin{theorem}\label{main}
For $2\le n\le6$,
\begin{equation}\label{strong}
 \gap_n:=\frac{n^2}{2} Z-\sum_{i=1}^n Z_i
 \ \ge\ 8\left(\frac n4-Q+\E U(H)\right).
\end{equation}
\end{theorem}
Thus $\gap_n\ge0$, with equality possible only if $Q=n/4$ and $\E U=0$.

For a \emph{ring}, arrange $n\ge3$ rows in a circle. Split each row into
a backward and a forward part of mass one each. Join every label in
each forward part to every label in the next row's backward part.
These are all the edges.

\begin{corollary}\label{ratio}
For $1\le n\le6$, $Z$ and every $Z_i$ are positive and
$\sum_{i=1}^n Z/Z_i\ge2$. For $3\le n\le6$, equality holds exactly
for rings after removing zero-mass labels.
\end{corollary}

\newpage
\section{The argument through four rows}\label{hand}
Let $I$ equal one if $H$ has no edges and zero otherwise, and let
$p=\E I$. Let $K$ count the rows $i$ for which $H-i$ has no edges.
Summing the deletion probabilities in Section~\ref{setup} gives
\begin{equation}\label{convert}
 Z=2^n p,\quad \sum_i Z_i=2^{n-1}\E K,\quad
 \gap_n=2^{n-1}\E(n^2 I-K).
\end{equation}
For two rows $\gap_2=4-8Q$. For three rows $p=1-Q+\E U$ and
$\sum_i Z_i=12-4Q$, so $\gap_3=32(3/4-Q)+36\E U$.

For four rows we retain a remainder in BeiningWu's argument
\cite[Section~6.1]{count}.
Let $M$ count unordered pairs of disjoint edges, $W$ unordered pairs
of incident edges, and $L$ three-edge paths, up to reversal and not necessarily induced.

\begin{lemma}\label{local}
Every graph on four vertices satisfies
\[
 K=4-2h+U,\qquad
 8I\ge 8(1-h+M)+4(W-L)+U .
\]
\end{lemma}
\begin{proof}
Sum $\ind_{\{e=0\}}=1-e+(e-1)_+$ over triples, where $e$ counts edges in the triple. Each edge occurs twice. Since any third edge connects a disjoint pair,
$L=(h-2)M$. With $W=\binom h2-M$ and $R=8I-8(1-h+M)-4(W-L)$ we get
\[
\begin{array}{c|ccccccccc}
 h&0&1&2&2&3&4&4&5&6\\
 M&0&0&0&1&0,1&1&2&2&3\\ \hline
 R&0&0&4&0&4&4&8&8&16\\
 \max U&0&0&1&0&3&4&4&6&8
\end{array}
\]
The last row uses $K\le1$ for $h=3$ and $K=0$ for $h\ge4$.
\end{proof}

For $i\ne j$, let $c_{ij}$ be one if $X_i$ and $X_j$ conflict and zero
otherwise. Given $X_i$, the probability that a fresh draw from row $j$
conflicts with it is $r_{ij}=w(N(X_i)\cap R_j)/2$.
Put $q_{ij}=\E c_{ij}$, $m_i=\sum_{j\ne i}r_{ij}\le1/2$ and $\mu_i=\E m_i$. Write
\[
 A=\sum_i\mu_i^2,\quad B=\sum_i\E m_i^2,\quad
 C=\sum_{i<j}q_{ij}^2,\quad D=\sum_{i\ne j}\E r_{ij}^2.
\]
By independence for disjoint edges and conditional independence for wedges,
\[
 2\E M=Q^2+C-A,\qquad 2\E W=B-D .
\]
Given the labels at $i,j$, the expected number of paths with middle edge $ij$ is
\[
 c_{ij}\!\!\!\sum_{\substack{k,\ell\notin\{i,j\}\\k\ne\ell}}
 r_{ik}r_{j\ell}
 \ \le\ c_{ij}(m_i-r_{ij})(m_j-r_{ji}).
\]
We added the terms with $k=\ell$. Since $m_i,m_j\le1/2$, the expectation is at most
\[
 \E\bigl[c_{ij}(\one-r_{ij})(\one-r_{ji})\bigr]
 \le q_{ij}/4-\one\E(r_{ij}^2+r_{ji}^2)+q_{ij}^2 .
\]
Indeed, $\E[c_{ij}r_{ij}]=\E r_{ij}^2$ and $\E[c_{ij}r_{ij}r_{ji}]\le\E[r_{ij}r_{ji}]=q_{ij}^2$.

Thus $4\E L\le Q-2D+4C$. By Lemma~\ref{local},
\[
 8p\ge 8-9Q+4Q^2-4A+2B+\E U
     \ge 8-11Q+4Q^2+\E U ,
\]
since $B\ge A$ and $A\le\sum_i\mu_i/2=Q$. Thus \eqref{convert} gives
\[
 \gap_4/8\ge 4(1-Q)+8(1-Q)^2+\E U .
\]
This proves \eqref{strong} for four rows.

\newpage
\section{A finite test for the deletion inequality}\label{test}
Sinity \cite[Section~7]{count} uses samples with repeated rows and products of degree slacks to certify a lower bound on $Z$. We use a different sampling convention that puts the deletion counts and the correction terms into a single test on graphs. The test works at any fixed $n$, although its feasibility depends on $n$.

Draw $n$ independent positions. Each position first chooses a row uniformly
from $\N$, then a label from that row according to the probabilities in
Section~\ref{setup}. Rows and labels may repeat. For instance, if the sampled
rows are $(2,1,2,3)$, positions 1 and 3 come from the same row but may
carry different labels. Record the partition of the positions
by equality of rows, and the conflict graph $G$ on the positions. We call this
pair a \emph{pattern}. Each block of the partition is independent in $G$.
Let $B_v$ denote the block of position $v$ and write $c_{vx}$ for adjacency.
Use $h,I,K,U$ for graph statistics as before. Define
\begin{equation}\label{goal}
 F(G)=
 \begin{cases}
 2^{n-1}(n^2 I-K)-2n+8h-8U,&\text{if all blocks are singletons},\\
 0,&\text{otherwise}.
 \end{cases}
\end{equation}
We suppress the partition in the notation. Conditional on distinct rows,
the graph has the law of $H$ up to relabeling. Thus $\E F(G)$ is $n!/n^n$
times the difference between the two sides of \eqref{strong}.

For a set of retained positions $S$, coefficients indexed by $S$ may depend
only on the pattern restricted to $S$ and the indicated marks. They are
invariant under permutations of positions and renaming of rows. We use
the following three families of integers.
\begin{itemize}
\item $\gamma_S(B)$, of either sign, for a marked block of $S$ when $|S|=n-1$,
\item $\alpha_S(x)\ge0$ for a marked position $x\in S$ when $|S|=n-1$,
\item $\beta_S(x,y)=\beta_S(y,x)\ge0$ for $x,y\in S$ when $|S|=n-2$, allowing $x=y$.
\end{itemize}
Write $S_v=\N\setminus\{v\}$, $S_{uv}=\N\setminus\{u,v\}$, and $t_{vx}=1-2n c_{vx}$.
For a block $B$ of $S_v$, write $v\sim B$ when $v$ belongs to the same row
as the members of $B$. Define
\begin{align}
 R_1(G)&=\sum_v\left[
 \sum_{B\text{ block of }S_v}\gamma_{S_v}(B)(n\ind_{\{v\sim B\}}-1)
 +\sum_{x\in S_v}\alpha_{S_v}(x)t_{vx}\right],\label{one}\\
 R_2(G)&=\sum_{u\ne v}\ \sum_{x,y\in S_{uv}}\beta_{S_{uv}}(x,y)t_{ux}t_{vy}.\label{two}
\end{align}
Both sums in \eqref{two} are over ordered pairs.

\begin{lemma}\label{cert}
If a positive integer $d_0$ and the three families satisfy
\begin{equation}\label{point}
 d_0 F(G)\ \ge\ R_1(G)+R_2(G)
\end{equation}
for every pattern on $n$ positions, then \eqref{strong} holds for $n$ rows.
\end{lemma}
\begin{proof}
Condition on all retained rows and labels. In \eqref{one} the omitted row
matches a given retained block with probability $1/n$, so the $\gamma$
terms have mean zero. For a retained position $x$, write $d(x)$ for
the total mass of neighbors of its label in the original system.
A fresh position conflicts with $x$ with probability $d(x)/(2n)$, hence
the conditional mean of $t_{vx}$ is $1-d(x)\ge0$. In \eqref{two} the two
omitted positions are independent given the retained data. The conditional
mean of $t_{ux}t_{vy}$ is $(1-d(x))(1-d(y))$, even for $x=y$.
All coefficients are fixed by the conditioning. Taking expectations in
\eqref{point} proves $\E F(G)\ge0$ and gives the claim.
\end{proof}

\newpage
\section{The five- and six-row certificates}\label{files}
For each $n$ we supply the coefficients in Lemma~\ref{cert} in a separate file.
The files are \texttt{certificate5.json} and \texttt{certificate6.json}.
The checker \texttt{verify.py} uses only integer arithmetic and the Python
standard library.
\begin{table}[ht]
\centering
\caption{Nonzero coefficient orbits and full graph tests. The last column counts tests attaining equality in \eqref{point}.}
\label{counts}
\begin{tabular}{@{}r rrr rr@{}}
\toprule
$n$ & $\gamma$ & $\alpha$ & $\beta$ & Tests & Equalities\\
\midrule
5&66&81&28&2\,001&143\\
6&536&719&201&68\,897&629\\
\bottomrule
\end{tabular}
\end{table}

\subsection{How to read the integers}
The field \texttt{D} gives $d_0$. Each entry of \texttt{terms} gives a family
(\texttt{g}, \texttt{a} or \texttt{b}), a string of block sizes, an edge mask,
one or two marks, and the integer coefficient. Number positions and blocks
from zero in the files. The blocks occupy consecutive positions. Order the
pairs $i<j$ from different blocks lexicographically, starting with bit zero
of the mask. A set bit indicates an edge. The mark of a $\gamma$ term is
a block number. All other marks are position numbers. For example,
\[
 \texttt{["b","3",0,0,1,128880000]}
\]
in the five-row file gives $\beta$ for two distinct marked positions in
one block of size three. This pattern has no edges.

\subsection{A sample check}
Take $n=5$ with five singleton blocks and no edges. Then $F=310$ and all
$t_{vx}=1$. Deleting any one position gives four singleton blocks, none
matching the omitted row. The entries with block sizes \texttt{1111} and mask
zero give $\gamma=-93695810580$ and $\alpha=128700540$ at every mark.
After two deletions the corresponding entries with sizes \texttt{111} give
$\beta_{=}=128880000$ for identical marks and $\beta_{\ne}=945141480$
for distinct marks. Thus
\[
 R_1+R_2=20(\alpha-\gamma)+20(3\beta_{=}+6\beta_{\ne})
 =310\cdot 6444000000=d_0F .
\]

\subsection{Exhaustion}
Extend each entry by every permutation of its positions, transporting the
marks and renumbering blocks in order of first appearance. Require coincident
entries to agree, and set unspecified entries to zero. Check the signs and
$d_0>0$. For every integer partition $\lambda$ of $n$, take consecutive blocks
of the given sizes and enumerate all edge masks between blocks. This tests
\[
 \sum_{\lambda\vdash n} 2^{\sum_{i<j}\lambda_i\lambda_j}
\]
patterns, since every row partition can be put in this form by a permutation.
For each mask, compute \eqref{goal} and both sums by deleting the indicated
positions. Verify \eqref{point} without division. The results in
Table~\ref{counts} and Lemma~\ref{cert} complete the proof of Theorem~\ref{main}.

\subsection{Finding the coefficients}
The constraints are linear. We first solved them in floating point with
a positive margin away from patterns realizable on a ring. We imposed exact
equalities on ring patterns by rational elimination, rounded the free
variables, recovered the pivot variables, and cleared denominators.
Only the resulting integers enter the verification.

\newpage
\section{The ratio and its equality cases}\label{equal}
\begin{proof}[Proof of Corollary~\ref{ratio}]
For a single row $Z=2$ and $Z_1=1$. Deleting a row preserves the hypotheses.
By induction each $Z_i$ is positive, and \eqref{strong} then gives $Z>0$.
Cauchy--Schwarz yields
\[
 \sum_i \frac{Z}{Z_i}\ \ge\ \frac{n^2 Z}{\sum_i Z_i}\ \ge\ 2 .
\]

Suppose $n\ge3$ and equality holds. Then $\gap_n=0$, so $Q=n/4$ and
$\E U=0$. Discard zero-mass labels. The degree bound is saturated at
every label, because the mean degree of every chosen position is $1/2$.
Every label has neighbors in just one row. Otherwise, selecting that label
and two neighbors in different rows would give a positive probability of
$U>0$.

Join two rows when some labels in them conflict. In row $i$, the labels
whose neighbors lie in row $j$ form a part of mass at least one if it is
nonempty. Indeed, any of their neighbors in $j$ has neighbor mass one,
all in that part. The two facing parts have equal mass, by summing the
products of endpoint masses over their edges from either side. Thus
each row has one part of mass two or two parts of mass one.

The first kind of row belongs to an isolated pair of rows. All remaining
components are cycles, with complete conflict between facing unit parts.
Such a cycle is a ring. Its independent choices select the forward
part everywhere or the backward part everywhere. Hence a ring of size
$k$ has count $2$, and after a deletion the remaining path has count $k$,
since the direction can switch only once, from backward to forward.
An isolated pair also has count $2$ and deletion counts $2$.

Counts multiply across components. If their sizes are $k_1,\ldots,k_t$,
then $\sum_i Z_i/Z=\sum_j k_j^2/2$. This is $n^2/2$ only for $t=1$.
For $n\ge3$ the unique component must therefore be a ring. Conversely,
a ring attains equality by the counts just computed.
\end{proof}

\subsection{Scope}
Our proof gives no conclusion for $n\ge7$ and does not settle the separate
question $\sum_i 1/Z_i\le1$ in general.

\section*{Use of artificial intelligence}
GPT-6.3 Astra is used to assist in this project, including selecting this question, developing the argument,
searching for the cuts, writing the verification code and drafting the text.

\end{document}